%% file: sixv-antiferroelectric.tex
\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor,xurl}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\tikzset{every picture/.append style={line width=0.6pt}}
\hypersetup{pdftitle={Uniqueness of the zero-slope phase in the antiferroelectric six-vertex model},pdfauthor={Yan Ru Pei},pdfkeywords={six-vertex model, antiferroelectric phase, gradient Gibbs measures, zero slope, height functions, ergodicity}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}
\newcommand{\Lev}{L_{\mathrm{ev}}}
\newcommand{\GP}{\mathrm{GP}}
\newcommand{\HF}{\mathrm{HF}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\grad}{\operatorname{grad}}
\newcommand{\ind}[1]{\mathbf 1_{\{#1\}}}
\title{Uniqueness of the zero-slope phase in the\\ antiferroelectric six-vertex model}
\author{Yan Ru Pei\\[0.3em]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{November 2026}
\begin{document}
\maketitle
\begin{abstract}
For the square-lattice six-vertex model with $a=b=1$ and $c>2$, we prove that there is exactly one
gradient Gibbs measure of slope zero that is invariant and ergodic under all lattice translations.
It is smooth and equals the equal mixture of the two distinct gradient laws of the localised
height states constructed by Glazman and Peled. Under parity-preserving translations, the
invariant ergodic gradient Gibbs measures of slope zero are exactly those two laws, both extremal.
We also prove that every height Gibbs measure invariant and ergodic under parity-preserving
translations is extremal and belongs to the Glazman--Peled family. The proof combines their
classification of extremal invariant height states with the smooth-phase structure at rational
slopes: a competing phase must be smooth, and its two height components are invariant under
parity-preserving translations. This identifies both components and excludes a further phase.
The height-offset spectrum of the unique phase is uniform on $\{1/4,3/4\}$ in the shifted height
coordinates.
\end{abstract}
\input{sec1-intro}
\input{sec2-states}
\input{sec3-uniqueness}
\input{sec4-heights}
\appendix
\input{appA}

\end{document}

%% file: sec1-intro.tex
\section{Introduction}\label{sec:intro}

In the antiferroelectric six-vertex model, the localised height states give two distinct gradient
states exchanged by an odd translation. Their equal mixture is ergodic under the full translation
group. The question is whether a further translation-ergodic gradient state of slope zero can
coexist with this mixture. We prove that it cannot when $a=b=1$ and $c>2$.

We index the faces of the square lattice by $x\in\Z^2$ and use height functions satisfying
\[
|h(x)-h(y)|=1\quad\text{if }|x-y|_1=1,
\qquad h(x)\equiv x_1+x_2\pmod 2.
\]
The six-vertex weights are $a=b=1$ and $c>2$, or equivalently $\Delta=1-c^2/2<-1$.
Arrow configurations are identified with height gradients. A \emph{phase} is a gradient Gibbs
measure invariant and ergodic under all translations of $\Z^2$; it has \emph{slope zero} if
$\E[h(e_i)-h(0)]=0$ for $i=1,2$. A gradient Gibbs measure is \emph{smooth} if it is the
gradient law of a Gibbs probability measure on heights, and \emph{rough} otherwise, following
\cite[p.~10]{Sheffield}. The finite-volume specification and the translation conventions are
given in Section~\ref{sec:states}.

Let $\HF^{n,n+1}$, $n\in\Z$, denote the height Gibbs measures of
Glazman--Peled~\cite[Theorem~2(1)]{GP}, obtained by taking infinite-volume limits with the flat
boundary heights $n,n+1$. Put
\begin{equation}\label{eq:shifted}
\psi(x)=\frac{h(x)+x_1+x_2}{2},\qquad
\nu_n=\operatorname{Law}_{\HF^{n,n+1}}(\psi),\qquad g_n=\grad\nu_n.
\end{equation}
Then $\psi(x+e_i)-\psi(x)\in\{0,1\}$. In these coordinates, zero height slope is the
gradient slope $u=(1/2,1/2)$. Write $\theta_v\psi(x)=\psi(x+v)$ and use the same notation
for the induced action on laws and gradients.

\begin{theorem}[The full translation group]\label{thm:main}
Let $a=b=1$ and $c>2$. The measures $g_n$ depend only on $n\bmod 2$, satisfy $g_0\ne g_1$, and obey
\begin{equation}\label{eq:grad-orbit}
\theta_vg_n=g_{n+v_1+v_2}\qquad(v\in\Z^2).
\end{equation}
The measure
\[
\mu_\GP=\tfrac12(g_0+g_1)
\]
is a smooth phase of slope zero. Every gradient Gibbs measure of slope zero that is invariant
and ergodic under all translations of $\Z^2$ equals $\mu_\GP$.
\end{theorem}

The group in this statement matters. Define the index-two subgroup
\[
\Lev=\{v\in\Z^2:v_1+v_2\text{ is even}\}.
\]
For an $\Lev$-invariant gradient measure, slope zero means
$\E[h(v)-h(0)]=0$ for every $v\in\Lev$, or equivalently
$\E[\psi(v)-\psi(0)]=(v_1+v_2)/2$.

\begin{corollary}[Parity-preserving translations]\label{cor:parity}
Let $a=b=1$ and $c>2$. The gradient Gibbs measures of slope zero that are invariant and ergodic
under $\Lev$ are exactly $g_0$ and $g_1$. Both are extremal gradient Gibbs measures.
\end{corollary}

Thus $\mu_\GP$ is ergodic under all translations even though it is not extremal in the convex
set of gradient Gibbs measures. Its two extremal components are exchanged by translations
outside $\Lev$ (Figure~\ref{fig:translations}). Ergodicity and Gibbs extremality are different
properties here.
\input{fig-translations}

\begin{corollary}[Height states]\label{cor:heights}
Let $a=b=1$ and $c>2$. Every Gibbs probability measure on heights that is invariant and ergodic
under the parity-preserving translations $h(x)\mapsto h(x+v)$, $v\in\Lev$, is extremal and
equals $\HF^{n,n+1}$ for some $n\in\Z$.
\end{corollary}

Glazman and Peled construct the states $\HF^{n,n+1}$ and classify the height Gibbs states that
are both extremal and invariant under parity-preserving translations~\cite[Theorem~2(1), p.~7]{GP}.
They explicitly distinguish this classification from uniqueness among all zero-slope gradient
states~\cite[p.~10, before Corollary~2.1]{GP}. Their remark following Theorem~2 asserts the
height-state conclusion by reference to Sheffield's theory. Corollary~\ref{cor:heights} supplies
the argument for $a=b=1$, $c>2$ without assuming extremality. Theorem~\ref{thm:main} supplies
the zero-slope gradient classification in the same parameter range.

The proof uses the smooth-phase structure developed in~\cite{Slopes}, following Sheffield's
cluster-swapping and height-offset framework~\cite[Chapter~8]{Sheffield}. Two distinct
phases at an interior slope are smooth~\cite[Theorem~1.5(i)]{Slopes}. At $u=(1/2,1/2)$, a
smooth phase has two extremal height components modulo integer shifts, with covariance
$\theta_v\nu^{(t)}=\nu^{(t+u\cdot v)}$~\cite[Theorem~1.4 and its proof]{Slopes}.
For $v\in\Lev$, this covariance becomes ordinary translation invariance of $h$.
Glazman--Peled's classification therefore identifies each component. This is the decisive
step: the rational-slope structure turns a statement about extremal height states into a
classification of gradient phases.

Section~\ref{sec:states} records the properties of the localised states needed for the proof.
Section~\ref{sec:unique} carries out the identification and proves
Corollary~\ref{cor:parity}. Section~\ref{sec:heights} proves
Corollary~\ref{cor:heights} and computes the offset spectrum. Two standard measure-theoretic
lemmas are proved in Appendix~\ref{app:lemmas}.

Together with the zero-slope uniqueness result for $1<c\le2$ in~\cite[Theorem~1.2]{Zero},
Theorem~\ref{thm:main} covers zero slope for every $c>1$. The present argument uses the
localised states only for $c>2$ and does not address unequal weights $a\ne b$ or other slopes.
Ergodicity is retained throughout: a translation-invariant mixture of phases at different
slopes may have mean slope zero.

%% file: fig-translations.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth, every node/.style={font=\small}]
\node[draw,rounded corners,minimum width=2.0cm,minimum height=0.7cm] (a) at (0,0) {$g_0$};
\node[draw,rounded corners,minimum width=2.0cm,minimum height=0.7cm] (b) at (7.4,0) {$g_1$};
\draw[->,bend left=20] (a) to node[above] {$\theta_{e_1}$} (b);
\draw[->,bend left=20] (b) to node[below] {$\theta_{e_1}$} (a);
\node at (0,-1.05) {$\Lev$ fixes $g_0$};
\node at (7.4,-1.05) {$\Lev$ fixes $g_1$};
\node[align=center] at (3.7,-2.0) {$\displaystyle\mu_\GP=\tfrac12(g_0+g_1)$\\[3pt]
ergodic under $\Z^2$};
\end{tikzpicture}
\caption{The two extremal zero-slope gradient states form a single orbit under lattice
translations. Each is ergodic under $\Lev$; the equal mixture is ergodic under $\Z^2$.
Theorem~\ref{thm:main} excludes any additional phase of slope zero.}
\label{fig:translations}
\end{figure}

%% file: sec2-states.tex
\section{Heights and the localised states}\label{sec:states}

\subsection{Specification and translation conventions}

Let $\Omega$ consist of the functions $\psi:\Z^2\to\Z$ whose increments in each positive
coordinate direction lie in $\{0,1\}$. For $x\in\Z^2$, let
$B(x)=\{x,x+e_1,x+e_2,x+e_1+e_2\}$. The weight $w_x$ of the vertex surrounded by $B(x)$ is $c$
when the corresponding unshifted heights $h$ alternate cyclically between two consecutive
integers, and is $1$ otherwise.
Equivalently, with
\[
\varepsilon_+(\psi,x)=\ind{\psi(x+e_1+e_2)-\psi(x)=1},\qquad
\varepsilon_-(\psi,x)=\ind{\psi(x+e_1)=\psi(x+e_2)},
\]
we have
\begin{equation}\label{eq:weight}
w_x(\psi)=c^{\varepsilon_+(\psi,x)+\varepsilon_-(\psi,x)-1}.
\end{equation}
Indeed, a cyclic sequence of four nearest-neighbour increments of $h$ has two $+1$ and two
$-1$ steps. In the alternating case both diagonal pairs of heights are equal; otherwise exactly
one diagonal pair is equal. This gives~\eqref{eq:weight} and the two type-$c$ vertices.

For a finite set $\Lambda$ of faces, $\gamma_\Lambda(\cdot\mid\psi)$ is the probability
measure on admissible fillings agreeing with $\psi$ off $\Lambda$, weighted by
$\prod_{x:B(x)\cap\Lambda\ne\varnothing}w_x$. A Gibbs measure on heights satisfies
$\nu\gamma_\Lambda=\nu$ for every finite $\Lambda$. Since these kernels commute with adding
an integer constant to $\psi$, they also act on configurations modulo constants. A gradient
Gibbs measure satisfies the corresponding consistency equations on this quotient. We write
$\grad\nu$ for the pushforward of a height measure, and $\nu+k$ for the law of $\psi+k$.

This specification agrees with that of~\cite{GP} under~\eqref{eq:shifted}. For a lattice
domain $D$, let $\Lambda_D$ be its interior faces. Every vertex whose surrounding block meets
$\Lambda_D$ belongs to $D$; any remaining vertex of $D$ has weight determined by the exterior
heights. These remaining factors cancel on normalisation, so the finite-volume laws agree.
Conversely, every finite $\Lambda$ is contained in $\Lambda_D$ for a square domain $D$;
consistency of the kernels gives
$\gamma_{\Lambda_D}\gamma_\Lambda=\gamma_{\Lambda_D}$.
The two formulations therefore give the same infinite-volume Gibbs measures. Extremality is
equivalent to triviality of the appropriate tail sigma-field~\cite[Lemma~3.2.1(2)]{Sheffield}.

An ordinary translation of $\psi$ induces the height transformation
\begin{equation}\label{eq:height-trans}
T_vh(x)=h(x+v)+v_1+v_2.
\end{equation}
For $v\in\Lev$, let $\sigma_vh(x)=h(x+v)$; this preserves the chosen height parity.
Both transformations preserve the local weights, and adding a constant preserves them as
well. In particular,
\begin{equation}\label{eq:invariance-dictionary}
\theta_v\nu=\nu+\tfrac12(v_1+v_2)
\quad\Longleftrightarrow\quad
\operatorname{Law}_\nu(h)\text{ is }\sigma_v\text{-invariant},\qquad v\in\Lev.
\end{equation}
This follows by comparing the laws of $\sigma_vh+(v_1+v_2)$ and $h+(v_1+v_2)$.

\subsection{The two gradient states}

Theorem~2(1) of Glazman--Peled~\cite{GP} gives, for $a+b<c$, the limits
$\HF^{n,n+1}$ from flat boundary conditions, independent of the exhausting sequence of
domains. These states are extremal and invariant under $\sigma_v$, $v\in\Lev$.
Every height Gibbs state with those two properties belongs to this family. We use this
theorem only with $a=b=1$, $c>2$. Its reflection symmetry also gives
\begin{equation}\label{eq:means}
\E_{\HF^{n,n+1}}[h(0)+h(e_1)]=2n+1.
\end{equation}
The means are finite; alternatively this follows from the moment statement for extremal
height measures in~\cite[Lemma~5.5]{Slopes}.

\begin{lemma}\label{lem:states}
For $c>2$, the measures $\nu_n$ are pairwise distinct extremal Gibbs measures on heights and
\begin{equation}\label{eq:height-orbit}
\nu_{n+2}=\nu_n+1,\qquad \theta_v\nu_n=\nu_{n+v_1+v_2}\quad(v\in\Z^2).
\end{equation}
Writing $\alpha_n=\E_{\nu_n}h(0)$, the mean of $h$ under $\nu_n$ is $\alpha_n$ on even
faces and $2n+1-\alpha_n$ on odd faces. The gradient laws $g_n$ are extremal gradient Gibbs
measures, satisfy~\eqref{eq:grad-orbit}, and obey $g_{n+2}=g_n$ and $g_0\ne g_1$.
\end{lemma}

\begin{proof}
Let $t_n$ be the flat boundary height taking values in $\{n,n+1\}$ according to face parity.
Then $t_n+2=t_{n+2}$ and $T_vt_n=t_{n+v_1+v_2}$. Translating a finite-volume measure on $D$
by $T_v$ gives the measure on $D-v$ with boundary $T_vt_n$. The infinite-volume limit is
independent of the domain sequence, so~\eqref{eq:height-orbit} follows. Extremality follows
from the cited theorem and the identification of the specifications.

The two parity classes have constant means by $\Lev$-invariance. Equation~\eqref{eq:means}
identifies their sum and distinguishes the measures $\nu_n$. For extremal height Gibbs
measures, the gradient law is extremal; two such height measures with the same gradient law
differ by an integer shift~\cite[Lemma~6.3(a),(b)]{Slopes}. Consequently $g_n$ is extremal
and the covariance follows from~\eqref{eq:height-orbit}. If $g_0=g_1$, the same lemma would
give $\nu_1=\nu_0+k=\nu_{2k}$ for an integer $k$, contrary to their distinctness.
\end{proof}

\begin{proposition}\label{prop:existence}
The measure $\mu_\GP=\tfrac12(g_0+g_1)$ is a smooth phase of slope zero. Each $g_i$, $i=0,1$,
is invariant and ergodic under $\Lev$.
\end{proposition}

\begin{proof}
The measure $\mu_\GP$ is the gradient law of the height Gibbs measure
$\tfrac12(\nu_0+\nu_1)$, so it is smooth. Lemma~\ref{lem:states} implies that $\Lev$ fixes
each $g_i$, whereas translations outside $\Lev$ exchange them; hence $\mu_\GP$ is
$\Z^2$-invariant.

For an $\Lev$-invariant gradient event $A$, its inverse image under $\grad$ is invariant
under every $\sigma_v$, $v\in\Lev$: the actions $T_v$ and $\sigma_v$ differ by a
constant, which does not affect gradients. The height law $\nu_i$ is tail-trivial and
$\Lev$-invariant, so Lemma~\ref{lem:tail-ergodic} gives $g_i(A)\in\{0,1\}$.
If $A$ is invariant under the full translation group modulo $\mu_\GP$-null sets, it is
also invariant modulo $g_0$- and $g_1$-null sets, and
$g_1(A)=g_0(\theta_{e_1}^{-1}A)=g_0(A)$. Thus $\mu_\GP(A)\in\{0,1\}$.

Finally the two mean increments cancel. Lemma~\ref{lem:states} gives, for $i=1,2$,
\[
\E_{g_0}[h(e_i)-h(0)]=1-2\alpha_0,
\qquad
\E_{g_1}[h(e_i)-h(0)]=2\alpha_0-1.
\]
For the second identity use $\nu_1=\theta_{e_1}\nu_0$ and
\eqref{eq:height-trans}: $e_i+e_1$ is even and $e_1$ is odd. Therefore
$\E_{\mu_\GP}[h(e_i)-h(0)]=0$.
\end{proof}

%% file: sec3-uniqueness.tex
\section{Identification of every zero-slope phase}\label{sec:unique}

We use two structural facts from~\cite{Slopes}. We state only their specialisation needed
here. Their proof extends Sheffield's smooth-phase and offset analysis to the diagonal
interactions of the six-vertex specification.

\begin{proposition}[Smooth-phase structure, {\cite[Theorems~1.5(i) and~1.4]{Slopes}}]
\label{prop:structure}
Let $a=b=1$ and $c>1$.
\begin{enumerate}
\item If two distinct phases have the same slope $u\in(0,1)^2$ in the $\psi$ coordinates,
both are smooth.
\item If $\mu$ is a smooth phase of slope $u=(1/2,1/2)$, there is $t\in[0,1/2)$ and a family
of extremal height Gibbs measures $\nu^{(s)}$, $s\in t+\tfrac12\Z$, such that
\begin{align}
\nu^{(s+1)}&=\nu^{(s)}+1,&
\theta_v\nu^{(s)}&=\nu^{(s+(v_1+v_2)/2)},\label{eq:component-covariance}\\
\mu&=\tfrac12\bigl(\grad\nu^{(t)}+\grad\nu^{(t+1/2)}\bigr).
\label{eq:component-mixture}
\end{align}
\end{enumerate}
\end{proposition}

The mixture identity~\eqref{eq:component-mixture} is the canonical-lift construction in the
proof of~\cite[Theorem~1.4, Section~7]{Slopes}, with the two-element offset group
$G_u=\{0,1/2\}$. We need its existence and covariance, rather than its uniqueness
conclusion for a prescribed offset class.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:states} and Proposition~\ref{prop:existence} give the stated properties of
$g_n$ and the existence of $\mu_\GP$. Let $\mu$ be any phase of slope zero, and suppose
$\mu\ne\mu_\GP$. By Proposition~\ref{prop:structure}(1), $\mu$ is smooth. Apply part~(2)
to its shifted slope $u=(1/2,1/2)$.

For every $v\in\Lev$, the number $(v_1+v_2)/2$ is an integer. The first identity in
\eqref{eq:component-covariance} therefore gives
\[
\theta_v\nu^{(t)}=\nu^{(t)}+\frac{v_1+v_2}{2}.
\]
By~\eqref{eq:invariance-dictionary}, the $h$-law of $\nu^{(t)}$ is invariant under all
parity-preserving translations. It is also an extremal height Gibbs state. Glazman--Peled's
classification~\cite[Theorem~2(1)]{GP} identifies it with $\HF^{m,m+1}$ for an integer $m$,
that is, $\nu^{(t)}=\nu_m$ in shifted coordinates. Its other component is then
\[
\nu^{(t+1/2)}=\theta_{e_1}\nu^{(t)}=\theta_{e_1}\nu_m=\nu_{m+1}.
\]
Substituting in~\eqref{eq:component-mixture} gives
$\mu=\tfrac12(g_m+g_{m+1})=\tfrac12(g_0+g_1)=\mu_\GP$, a contradiction.
\end{proof}

The role of zero slope is precise: it makes the covariance of each height component an
ordinary parity-preserving translation invariance. At another rational slope, the corresponding
height action includes a nonzero tilt, so the same classification cannot be applied. The
condition $c>2$ supplies the localised height states and their classification; the structural
proposition applies for all $c>1$.

\begin{proof}[Proof of Corollary~\ref{cor:parity}]
By Lemma~\ref{lem:states} and Proposition~\ref{prop:existence}, $g_0,g_1$ are extremal
gradient Gibbs measures, invariant and ergodic under $\Lev$. Their height means are
constant on each parity class, so their slope on $\Lev$ is zero.

Conversely, let $\mu$ be an $\Lev$-invariant, $\Lev$-ergodic gradient Gibbs measure with
\[
s(v):=\E_\mu[\psi(v)-\psi(0)]=\tfrac12(v_1+v_2),\qquad v\in\Lev.
\]
Set $\mu'=\tfrac12(\mu+\theta_{e_1}\mu)$. Translation covariance of the specification
makes $\mu'$ gradient Gibbs. The subgroup $\Lev$ fixes both summands and every odd
translation exchanges them, so $\mu'$ is $\Z^2$-invariant. A full-translation-invariant
event has $\mu$-probability zero or one and the same probability under
$\theta_{e_1}\mu$, so $\mu'$ is $\Z^2$-ergodic.

Let $S$ be its $\psi$-slope. For $v\in\Lev$,
\[
S\cdot v=\tfrac12\bigl(s(v)+\E_\mu[\psi(v+e_1)-\psi(e_1)]\bigr)=s(v).
\]
The second equality follows from
\[
\E_\mu[\psi(v+e_1)-\psi(e_1)]-s(v)
=\E_\mu\bigl[(\psi(v+e_1)-\psi(v))-(\psi(e_1)-\psi(0))\bigr]=0,
\]
using $\theta_v$-invariance. Since $\Lev$ has full rank, $S=(1/2,1/2)$.
Theorem~\ref{thm:main} now gives $\mu+\theta_{e_1}\mu=g_0+g_1$. Distinct
$\Lev$-ergodic invariant probability measures are mutually singular; uniqueness of the
ergodic decomposition therefore implies $\mu\in\{g_0,g_1\}$.
\end{proof}

%% file: sec4-heights.tex
\section{Height states and their offsets}\label{sec:heights}

\subsection{Removing the extremality assumption}

An invariant height law need not have an integrable height at the origin. Its increments are
bounded, however, and Lemma~\ref{lem:coboundary} shows that those increments have mean zero
along its translation symmetries. This permits an application of
Corollary~\ref{cor:parity} without a moment assumption on the original height law.

\begin{proof}[Proof of Corollary~\ref{cor:heights}]
Write $\rho$ for the law in shifted coordinates of a height Gibbs measure invariant and
ergodic under $\sigma_v$, $v\in\Lev$. Its gradient law $\mu=\grad\rho$ is an
$\Lev$-invariant, $\Lev$-ergodic gradient Gibbs measure, since the gradient map is a
factor and $T_v$ differs from $\sigma_v$ by a constant. For each $v\in\Lev$,
\[
h(v)-h(0)=h(0)\circ\sigma_v-h(0),\qquad |h(v)-h(0)|\le |v|_1.
\]
Lemma~\ref{lem:coboundary} gives $\E_\rho[h(v)-h(0)]=0$.
Corollary~\ref{cor:parity} implies $\mu=g_i$ for some $i\in\{0,1\}$.

Take the extremal Gibbs decomposition
$\rho=\int\nu\,w(d\nu)$~\cite[Lemma~3.2.4]{Sheffield}. The gradient of every extremal
height component is an extremal gradient Gibbs measure~\cite[Lemma~6.3(a)]{Slopes}.
Because $g_i$ is extremal,
\[
g_i=\int\grad\nu\,w(d\nu)
\quad\Longrightarrow\quad \grad\nu=g_i\quad\text{for }w\text{-almost every }\nu.
\]
By~\cite[Lemma~6.3(b)]{Slopes}, every such component differs from $\nu_i$ by an integer
shift. Thus
\[
\rho=\sum_{k\in\Z}p_k\nu_{i+2k},\qquad p_k\ge0,\quad\sum_kp_k=1.
\]
All $\nu_{i+2k}$ are invariant under parity-preserving translations. Since an ergodic
probability measure is an extreme point of the invariant probability measures, exactly one
$p_k$ equals one. The corresponding $h$-law is $\HF^{i+2k,i+2k+1}$ and is extremal.
\end{proof}

\subsection{The offset class}

For an extremal height Gibbs measure with mean profile
$m_\nu(x)=\E_\nu\psi(x)$ at bounded distance from $u\cdot x$, its offset is
\cite[Section~6.1]{Slopes}
\[
a(\nu)=\liminf_{N\to\infty}\frac1{|\Lambda_N|}
\sum_{x\in\Lambda_N}\bigl(m_\nu(x)-u\cdot x\bigr),\qquad
\Lambda_N=[-N,N]^2\cap\Z^2.
\]
The height-offset spectrum of a smooth phase is the distribution of these offsets modulo one
in the extremal decomposition of a height lift~\cite[Definition~6.4]{Slopes}.

\begin{proposition}\label{prop:offset}
For $a=b=1$ and $c>2$,
\[
a(\nu_n)=\frac{2n+1}{4},\qquad
\Spec(\mu_\GP)=\tfrac12\delta_{1/4}+\tfrac12\delta_{3/4}.
\]
In the offset classification of~\cite[Theorem~1.4]{Slopes}, the unique zero-slope phase has
representative $t_{\mu_\GP}=1/4$ in $[0,1/2)$.
\end{proposition}

\begin{proof}
At $u=(1/2,1/2)$, equation~\eqref{eq:shifted} gives
$m_{\nu_n}(x)-u\cdot x=\tfrac12\E_{\nu_n}h(x)$.
By Lemma~\ref{lem:states}, the latter equals $\alpha_n/2$ on even faces and
$(2n+1-\alpha_n)/2$ on odd faces. The two parity classes have asymptotic density $1/2$,
so the displayed liminf is a limit equal to $(2n+1)/4$. The height lift
$\tfrac12(\nu_0+\nu_1)$ has offsets $1/4$ and $3/4$, each with weight $1/2$.
\end{proof}

%% file: appA.tex
\section{Two measure-theoretic lemmas}\label{app:lemmas}

The first lemma relates the tail triviality of a localised height state to its ergodicity.
The second permits the passage from an invariant height law to a zero-slope gradient law
without requiring the height itself to be integrable.

\begin{lemma}[Tail triviality and translation ergodicity]\label{lem:tail-ergodic}
Let $P$ be a tail-trivial probability measure on height configurations, invariant under
$\sigma_v$ for every $v$ in a full-rank subgroup $L'\subset\Lev$. Then $P$ is ergodic
under these translations.
\end{lemma}

\begin{proof}
Let $A$ satisfy $P(A\mathbin\triangle\sigma_v^{-1}A)=0$ for every $v\in L'$. Choose a
finite-coordinate event $B_k$, measurable in $\Lambda_{R_k}$, with
$P(A\mathbin\triangle B_k)<2^{-k}$. Choose $v_k\in L'$ such that
$|v_k|_\infty>R_k+k$, for instance a sufficiently large integer multiple of a fixed
nonzero vector in $L'$. Then
\[
P(A\mathbin\triangle\sigma_{v_k}^{-1}B_k)
=P(\sigma_{v_k}^{-1}(A\mathbin\triangle B_k))
=P(A\mathbin\triangle B_k)<2^{-k}.
\]
The first equality uses the invariance of $A$ modulo null sets, and the second the invariance
of $P$. The event $\sigma_{v_k}^{-1}B_k$ depends only on the heights in
$\Lambda_{R_k}+v_k$, disjoint from $\Lambda_k$. Borel--Cantelli gives
$\mathbf1_A=\lim_k\mathbf1_{\sigma_{v_k}^{-1}B_k}$ almost surely. The limsup of these
events is a tail event, so $P(A)\in\{0,1\}$.
\end{proof}

\begin{lemma}[Bounded coboundaries]\label{lem:coboundary}
Let $T$ preserve a probability measure $P$, and let $f$ be measurable and finite almost surely.
If $g=f\circ T-f$ is bounded, then $\E_Pg=0$.
\end{lemma}

\begin{proof}
The telescoping identity gives
\[
\frac1N\sum_{j=0}^{N-1}g\circ T^j=\frac{f\circ T^N-f}{N}.
\]
The left-hand side converges almost surely and in $L^1$ to $\E_P[g\mid\mathcal I]$ by
the ergodic theorem, where $\mathcal I$ is the invariant sigma-field. The right-hand side
converges to zero in probability, since $f\circ T^N$ has the same distribution as the
finite random variable $f$. Consequently $\E_P[g\mid\mathcal I]=0$ almost surely.
\end{proof}